\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{signed-flow-number-six}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{signed-flow-number-six}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.markings}
\definecolor{ink}{HTML}{174D56}
\definecolor{accent}{HTML}{9B3815}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}
\declaretheorem[name=Question,sibling=theorem]{question}

\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{question}{Question}{Questions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{signed-flow-number-six}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{signed-flow-number-six}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{signed-flow-number-six}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{signed-flow-number-six}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@B83\endcsname{%
  Andr\'e Bouchet.
  \href{https://doi.org/10.1016/0095-8956(83)90041-2}{\emph{Nowhere-zero integral flows on a bidirected graph}}.
  J.~Combin. Theory Ser.~B \textbf{34}(3) (1983), 279--292.}
\expandafter\def\csname paper@HLLL26\endcsname{%
  Miaomiao Han, Jiaao Li, You Lu and Rong Luo.
  \href{https://arxiv.org/abs/2612.40142}{\emph{A proof of Bouchet's 6-flow conjecture}}.
  Preprint, arXiv:2612.40142 (2026).}
\expandafter\def\csname paper@KLR17\endcsname{%
  Tom\'a\v{s} Kaiser, Robert Luko\v{t}ka and Edita Rollov\'a.
  \href{https://arxiv.org/abs/1608.06944}{\emph{Nowhere-zero flows in signed graphs: a survey}}.
  Lect. Notes Semin. Interdiscip. Mat. \textbf{14} (2017), 85--104.}
\expandafter\def\csname paper@K96\endcsname{%
  Martin Kochol.
  \href{https://doi.org/10.1006/jctb.1996.0032}{\emph{Snarks without small cycles}}.
  J.~Combin. Theory Ser.~B \textbf{67}(1) (1996), 34--47.}
\expandafter\def\csname paper@KM19\endcsname{%
  Anna Kompi\v{s}ov\'a and Edita M\'a\v{c}ajov\'a.
  \href{https://www.iam.fmph.uniba.sk/amuc/ojs/index.php/amuc/article/view/1312}{\emph{Flow number and circular flow number of signed cubic graphs}}.
  Acta Math. Univ. Comenian. (N.S.) \textbf{88}(3) (2019), 877--883.}
\expandafter\def\csname paper@KM22\endcsname{%
  Anna Kompi\v{s}ov\'a and Edita M\'a\v{c}ajov\'a.
  \href{https://doi.org/10.1016/j.disc.2022.112917}{\emph{Flow number and circular flow number of signed cubic graphs}}.
  Discrete Math. \textbf{345}(8) (2022), 112917.}
\expandafter\def\csname paper@MS15\endcsname{%
  Edita M\'a\v{c}ajov\'a and Eckhard Steffen.
  \href{https://doi.org/10.1016/j.disc.2015.01.009}{\emph{The difference between the circular and the integer flow number of bidirected graphs}}.
  Discrete Math. \textbf{338}(6) (2015), 866--867.}
\expandafter\def\csname paper@RZ11\endcsname{%
  Andr\'e Raspaud and Xuding Zhu.
  \href{https://doi.org/10.1016/j.jctb.2011.02.007}{\emph{Circular flow on signed graphs}}.
  J.~Combin. Theory Ser.~B \textbf{101}(6) (2011), 464--479.}
\expandafter\def\csname paper@SS15\endcsname{%
  Michael Schubert and Eckhard Steffen.
  \href{https://doi.org/10.1016/j.ejc.2015.02.007}{\emph{Nowhere-zero flows on signed regular graphs}}.
  European J.~Combin. \textbf{48} (2015), 34--47.}
\expandafter\def\csname paper@W84\endcsname{%
  Alfred Weiss.
  \href{https://doi.org/10.1007/BF02579225}{\emph{Girths of bipartite sextet graphs}}.
  Combinatorica \textbf{4} (1984), 241--245.}

\newcommand{\cM}{\mathcal{M}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\Phic}{\Phi_c}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\set}[1]{\{#1\}}
\tikzset{
  gv/.style={circle,fill=black,inner sep=0pt,minimum size=3.4pt},
  pe/.style={line width=.7pt},
  ne/.style={line width=.7pt,densely dashed},
  marr/.style={postaction={decorate,decoration={markings,
     mark=at position #1 with {\arrow{Stealth[length=4.2pt,width=3.6pt]}}}}},
  marr/.default=.58,
  pbox/.style={draw,rounded corners=2pt,line width=.7pt,fill=white,
     inner sep=2.5pt,minimum width=11mm,minimum height=5.5mm,font=\small}}
\newcommand{\gpdigon}[4]{%
  \node[gv] (#1a) at (#2,#3) {};
  \node[gv] (#1b) at ($(#2,#3)+(#4:.7)$) {};
  \draw[pe] (#1a) to[bend left=42] (#1b);
  \draw[ne] (#1a) to[bend right=42] (#1b);}
\newcommand{\gpframe}[2]{%
  \node[gv] (#1s) at (#2,0) {};
  \node[gv] (#1f) at ($(#2,0)+(2.4,0)$) {};
  \node[gv] (#1p) at ($(#2,0)+(1.2,1.8)$) {};
  \node[gv] (#1q) at ($(#2,0)+(1.2,-1.8)$) {};
  \draw[ne] (#1s)--(#1p);
  \draw[pe] (#1s)--(#1q) (#1p)--(#1f) (#1q)--(#1f);
  \gpdigon{#1c}{#2+1.2}{1.2}{-90}
  \gpdigon{#1d}{#2+1.2}{-.5}{-90}
  \draw[pe] (#1p)--(#1ca) (#1cb)--(#1da) (#1db)--(#1q);}

\title[Graph Puzzles V.7-preview: Signed cubic graphs with flow number 6]{Graph Puzzles V.7-preview: Signed cubic graphs with flow number $6$ and circular flow number close to $4$}
\author{Nikolay Ulyanov + AI-Slop}
\date{28 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles V.7-preview: Signed cubic graphs with flow number 6 and circular flow number close to 4},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
Let $\Phi$ and $\Phic$ denote the flow number and the circular flow
number of a flow-admissible signed graph. Kompi\v{s}ov\'a and
M\'a\v{c}ajov\'a conjectured that $\Phi-\Phic\le 1$ for every
flow-admissible signed cubic graph, and that every flow-admissible
signed graph without a nowhere-zero $5$-flow belongs to a family
$\cM$ generated from three types of basic graphs by two kinds of
extensions. For every integer $n\ge 2$ we construct a connected
bridgeless signed cubic graph on $6n$ vertices with $\Phi=6$ and
$\Phic=4+2/n$. None of these graphs belongs to $\cM$, and for
$n\ge 3$ they satisfy $\Phi-\Phic>1$. Thus the examples on $12$ and
$18$ vertices refute the second and first conjectures, respectively.
Together with the
$6$-flow theorem of Han, Li, Lu and Luo, the construction shows that
the supremum of $\Phi-\Phic$ over all flow-admissible signed cubic
graphs equals $2$. The same pairs of flow numbers are realised by
simple signed cubic graphs of arbitrarily large girth. For every
$m\ge 1$ we also obtain at least $\binom{4m+1}{2m}/(8m+2)$ signed
cubic graphs of order $20m+2$ with pairwise non-isomorphic underlying
graphs and flow number $6$. None arises from a smaller signed graph
by either extension. Hence the family $\cM$
cannot be completed by adding finitely many basic graphs.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

\narrowmeasure
A \emph{signed graph} $(G,\sigma)$ is a graph $G$ together with a
\emph{signature} $\sigma\colon E(G)\to\set{1,-1}$. Bouchet~\bothcite[-1.4cm]{B83}
began the systematic study of nowhere-zero flows on signed graphs. A flow
assigns to the two ends of every edge $e$ real numbers $z$ and
$-\sigma(e)z$, the \emph{contributions} of $e$ at its ends, in such a
way that the contributions at every vertex sum to zero. For a real
number $r\ge 2$, a \emph{circular $r$-flow} is a flow with
$1\le\abs{z}\le r-1$ on every edge, and a \emph{nowhere-zero
$k$-flow} is a circular $k$-flow all of whose contributions are
integers. A signed graph is \emph{flow-admissible} if it has a
nowhere-zero $k$-flow for some integer $k$. The \emph{flow number}
$\Phi(G,\sigma)$ of a flow-admissible signed graph is the least such
$k$, and its \emph{circular flow number} $\Phic(G,\sigma)$ is the
infimum of the numbers $r$ for which it has a circular $r$-flow;
thus $\Phic\le\Phi$. Bouchet conjectured that $\Phi(G,\sigma)\le 6$
for every flow-admissible signed graph. A proof of this conjecture
was recently given by Han, Li, Lu and Luo~\bothcite[-3.0cm]{HLLL26}.

Circular flows on signed graphs were first studied by Raspaud and
Zhu~\bothcite[-1.3cm]{RZ11}. If all edges are positive, then
$\Phi=\lceil\Phic\rceil$, and so $\Phi-\Phic<1$. Raspaud and Zhu proved
that $\Phi\le 2\lceil\Phic\rceil-1$ for every flow-admissible signed
graph, and they conjectured that $\Phi-\Phic<1$ holds in general.
Schubert and Steffen~\bothcite{SS15} disproved this conjecture with
signed graphs having $\Phi=5$ and $\Phic=3+2/t$ for integers $t\ge 1$.
Thus the difference approaches $2$.
M\'a\v{c}ajov\'a and Steffen~\bothcite{MS15} found signed graphs in
which it is arbitrarily close to $3$; see Section~2.6 of the survey of
Kaiser, Luko\v{t}ka and Rollov\'a~\bothcite{KLR17}. As observed
in~\bothcite{KM19}, these graphs have bridges and vertices of large
degree.

Kompi\v{s}ov\'a and M\'a\v{c}ajov\'a investigated the two numbers
for cubic graphs in~\citep{KM19}. See also~\bothcite{KM22}. We use
the definitions, conjectures and numbering of the 2019 paper~\citep{KM19}.
They proved that a flow-admissible signed cubic
graph has $\Phi=3$ if and only if $\Phic=3$, that $\Phi=4$ implies
$\Phic=4$, and that $\Phi=5$ implies $4\le\Phic\le 5$
\citep[Theorem~1]{KM19}. They also constructed infinitely many
bridgeless signed cubic graphs with $\Phi=5$ and $\Phic=4$, so that
the conjecture of Raspaud and Zhu fails for cubic graphs as well, and
they proposed the following weaker statement.

\begin{conjecture}[Kompi\v{s}ov\'a and M\'a\v{c}ajov\'a
{\citep[Conjecture~1]{KM19}}]\label{conj:gap}
Every flow-admissible signed cubic graph $(G,\sigma)$ satisfies
$\Phi(G,\sigma)-\Phic(G,\sigma)\le 1$.
\end{conjecture}

By the results just quoted, \Cref{conj:gap} holds for all signed cubic
graphs with flow number at most $5$. Their second conjecture concerns
the signed graphs with flow number $6$. \emph{Switching} at a vertex
reverses the signs of the edges incident with it, except for loops,
and two signatures of a graph are \emph{switching equivalent} if one
is obtained from the other by a sequence of switchings. Switching
changes neither $\Phi$ nor $\Phic$. Let $P^\sigma$ be the Petersen
graph in which the edges of one circuit of length $5$ are negative
and all other edges are positive, let $Q^\sigma$ be the cube with
three pairwise non-adjacent negative edges, one in each of the three
directions, and for $k\ge 1$ let $N^\sigma_{2k+1}$ be obtained from a
positive circuit of length $4k+2$ by replacing every second edge with
two parallel edges of different signs. These signed graphs have flow
number $6$ and are called \emph{basic}.

Let $(G,\sigma)$ be a signed graph and let $H$ be a bridgeless graph
disjoint from $G$, with all edges positive. Let $u$ be a vertex of
$G$ and $v$ a vertex of $H$, both of degree $3$ and incident with no
loop. Number the three edges at each vertex and write $u_i,v_i$ for
their respective neighbours along edge $i$, allowing repetitions.
The signed graph obtained from $G\cup H$ by deleting $u$ and $v$ and
joining $u_i$ to $v_i$ by an edge with the sign of the $i$th edge at
$u$, for $i=1,2,3$, is a
\emph{vertex-extension} of $(G,\sigma)$. Let $u_1u_2$ be an edge of
$G$ and $v_1v_2$ an edge of $H$. A signed graph obtained from
$G\cup H$ by deleting these two edges and adding edges $u_1v_1$ and
$u_2v_2$ whose signs have product $\sigma(u_1u_2)$ is an
\emph{edge-extension} of $(G,\sigma)$. The family $\cM$ consists of
the signed graphs switching equivalent to basic graphs and of all
signed graphs that arise from them by a finite sequence of vertex-
and edge-extensions.

\begin{conjecture}[Kompi\v{s}ov\'a and M\'a\v{c}ajov\'a
{\citep[Conjecture~2]{KM19}}]\label{conj:family}
Every flow-admissible signed graph without a nowhere-zero $5$-flow
belongs to $\cM$.
\end{conjecture}

Kompi\v{s}ov\'a and M\'a\v{c}ajov\'a proved that every flow-admissible
signed graph switching equivalent to a member of $\cM$ has
$\Phi=\Phic=6$ \citep[Theorem~4]{KM19}. In this paper we disprove both
conjectures.

\begin{theorem}\label{thm:family}
For every integer $n\ge 2$ there is a connected bridgeless signed
cubic graph $G_n$ of order $6n$ with
\[
  \Phi(G_n)=6\qquad\text{and}\qquad \Phic(G_n)=4+\frac{2}{n}.
\]
\end{theorem}

The graph $G_n$ is defined in \Cref{sec:gap}; the graphs $G_2$ and
$G_3$ are shown in Figure~\hyperlink{gp:fig:small}{2}. Since
$\Phic(G_n)<6$, the theorem of Kompi\v{s}ov\'a and M\'a\v{c}ajov\'a
quoted above shows that $G_n$ is not switching equivalent to a member
of $\cM$.

\begin{corollary}\label{cor:conjectures}
Let $G_n$ be the graphs of \Cref{thm:family}.
\begin{enumerate}
\item For every $n\ge 3$ the graph $G_n$ satisfies
$\Phi(G_n)-\Phic(G_n)=2-2/n>1$. In particular, the graph $G_3$ of
order $18$, with $\Phi=6$ and $\Phic=14/3$, is a counterexample to
\Cref{conj:gap}.
\item For every $n\ge 2$ the graph $G_n$ is flow-admissible, has no
nowhere-zero $5$-flow and does not belong to $\cM$. In particular, the
graph $G_2$ of order $12$, with $\Phi=6$ and $\Phic=5$, is a
counterexample to \Cref{conj:family}.
\end{enumerate}
\end{corollary}

A flow-admissible signed cubic graph with $\Phic<4$ has $\Phi=3$
(\Cref{lem:below-four}). Hence the theorem of Han, Li, Lu and Luo
gives $\Phi-\Phic\le 2$ for all flow-admissible signed cubic graphs,
and \Cref{thm:family} shows that this bound is best possible.

\begin{theorem}\label{thm:supremum}
The supremum of $\Phi(G,\sigma)-\Phic(G,\sigma)$ over all
flow-admissible signed cubic graphs $(G,\sigma)$ is $2$. The same
holds for the supremum over all connected bridgeless ones.
\end{theorem}

We use the $6$-flow theorem only for the upper bound in
\Cref{thm:supremum} and its equality case. We do not know whether the supremum is
attained, that is, whether $\Phi=6$ and $\Phic=4$ can occur
(\Cref{q:gap-two}).

The graphs $G_n$ have parallel edges. Replacing each vertex by a
copy of a bipartite cubic graph of large girth with one vertex
deleted changes neither of the two flow numbers. Connected bipartite
cubic graphs of arbitrarily large girth were constructed by
Weiss~\bothcite{W84}; see Kochol~\bothcite{K96}.

\begin{theorem}\label{thm:girth}
For all integers $n\ge 2$ and $g\ge 3$ there is a simple connected
bridgeless signed cubic graph of girth at least $g$ with flow number
$6$ and circular flow number $4+2/n$.
\end{theorem}

Like the graphs $G_n$, the graphs of \Cref{thm:girth} do not belong
to $\cM$, by the theorem of Kompi\v{s}ov\'a and M\'a\v{c}ajov\'a
quoted above. Thus \Cref{conj:family} fails for simple cubic graphs
of arbitrarily large girth, and so does \Cref{conj:gap}, by the case
$n\ge 3$.

Our last result shows that \Cref{conj:family} cannot be repaired by
enlarging the list of basic graphs by finitely many graphs. An
edge-extension increases the number of vertices, and so does a
vertex-extension by a graph $H$ with more than two vertices, while a
vertex-extension by a graph with two vertices leaves the number of
vertices unchanged. We call a signed graph
\emph{irreducible} if no signed graph switching equivalent to it is a
vertex-extension or an edge-extension of a signed graph with fewer
vertices.

\begin{theorem}\label{thm:irreducible}
For every integer $m\ge 1$ there are at least
\[
  \frac{1}{2(4m+1)}\binom{4m+1}{2m}
\]
pairwise non-isomorphic cubic graphs of order $20m+2$, each with a
signature for which the signed graph is connected, bridgeless and
irreducible and has flow number $6$.
\end{theorem}

Consequently, if every flow-admissible signed graph without a
nowhere-zero $5$-flow is to be generated from a set $\cB$ of signed
graphs by switching, vertex-extensions and edge-extensions, then
$\cB$ contains exponentially many graphs of order $20m+2$ for every
$m$ (\Cref{cor:basis}). The graphs $G_n$ are irreducible as well
(\Cref{thm:rings-irreducible}).

Our constructions start with rings of two-terminal signed graphs.
After the preliminaries in \Cref{sec:prelim}, we define the pieces
$D_0,D_1,\dots$ in \Cref{sec:pieces}. We prove
\Cref{thm:family,thm:supremum} in \Cref{sec:gap},
\Cref{thm:irreducible} in \Cref{sec:extensions} and
\Cref{thm:girth} in \Cref{sec:girth}.

\adaptivemeasure
\section{Signed graphs and flows}\label{sec:prelim}

Graphs are finite and may have parallel edges and loops. Every edge
has two \emph{ends}, each incident with a vertex, and the degree of a
vertex is the number of ends incident with it. A graph is
\emph{cubic} if it has at least one vertex and every vertex has
degree $3$. For a set $X$ of
vertices of a graph $G$ we write $G[X]$ for the subgraph induced by
$X$ and $\delta(X)$ for the set of edges with exactly one end in $X$.
A \emph{circuit} is a connected $2$-regular graph; two parallel edges
form a circuit of length $2$. The \emph{girth} of a graph is the
length of a shortest circuit in it.

Let $(G,\sigma)$ be a signed graph. The \emph{sign} of a circuit is
the product of the signs of its edges, and $(G,\sigma)$ is
\emph{balanced} if all its circuits are positive. Switching at a
vertex changes the signs of an even number of edges of every circuit.
Hence switching equivalent signed graphs have the same negative
circuits, and for every set $X$ of vertices the graph $G[X]$ is
balanced in both or in neither.

A \emph{flow} on $(G,\sigma)$ is a real function $\varphi$ on the set
of ends of the edges of $G$ such that
\begin{enumerate}[label=\textup{(F\arabic*)}]
\item $\varphi(t')=-\sigma(e)\varphi(t)$ for the two ends $t,t'$ of
every edge $e$, and
\item for every vertex $v$ the values of $\varphi$ on the ends
incident with $v$ sum to zero.
\end{enumerate}
If $e$ is not a loop and $v$ is incident with $e$, we write
$\varphi(e,v)$ for the value of $\varphi$ on the end of $e$ at $v$
and call it the \emph{contribution} of $e$ at $v$. The two
contributions of a positive edge are $z$ and $-z$, and those of a
negative edge are both equal to $z$. The number
$\abs{\varphi(e)}=\abs{z}$ is the \emph{absolute value} of $\varphi$
on $e$. In the language of bidirected graphs, the ends of the edges
are oriented, the two ends of a positive edge consistently and the
two ends of a negative edge both away from their vertices or both
towards them, and $\varphi$ takes the value $f(e)$ on an end directed
away from its vertex and $-f(e)$ on the other ends. Thus the
definitions of the Introduction agree with those
of~\citep{B83,KM19}. The flows on $(G,\sigma)$ form a real vector
space; in particular $-\varphi$ is a flow whenever $\varphi$ is.

If $\varphi$ is a flow on $(G,\sigma)$ and $\sigma'$ arises from
$\sigma$ by switching at $v$, then reversing the sign of $\varphi$ on
the ends incident with $v$ yields a flow on $(G,\sigma')$ with the
same absolute values. Therefore switching equivalent signed graphs
have the same flow number and the same circular flow number, and one
of them is flow-admissible if and only if the other is.

\begin{lemma}\label{lem:below-four}
Let $(G,\sigma)$ be a flow-admissible signed cubic graph with
$\Phic(G,\sigma)<4$. Then $\Phi(G,\sigma)=\Phic(G,\sigma)=3$.
\end{lemma}

\begin{proof}
By a theorem of Schubert and Steffen~\citep{SS15}, quoted as
Theorem~2 in~\citep{KM19}, the circular flow number of a signed cubic
graph is equal to $3$ or is at least $4$. Hence $\Phic(G,\sigma)=3$,
and $\Phi(G,\sigma)=3$ by \citep[Theorem~1(a)]{KM19}.
\end{proof}

\paragraph{Two-terminal graphs.}
A \emph{two-terminal graph} is a signed graph $P$ without loops with
two distinguished vertices of degree $2$, its \emph{entrance} $s_P$
and its \emph{exit} $f_P$, all of whose other vertices have
degree~$3$. For real numbers $x$ and $y$, a \emph{flow of $P$ from
$x$ to $y$} is a real function $\varphi$ on the ends of the edges of
$P$ that satisfies \textup{(F1)} and whose values on the ends
incident with a vertex $w$ sum to $x$ if $w=s_P$, to $-y$ if $w=f_P$,
and to zero otherwise. If $\varphi$ is a flow of $P$ from $x$ to $y$,
then $-\varphi$ is a flow of $P$ from $-x$ to $-y$.

Let $k\ge 2$ and let $P_1,\dots,P_k$ be pairwise disjoint
two-terminal graphs. We read the indices modulo $k$. The \emph{ring}
of $P_1,\dots,P_k$ is the signed graph obtained from their union by
adding, for $i=1,\dots,k$, a positive edge $e_i$ that joins the exit
of $P_i$ to the entrance of $P_{i+1}$. We call the edges $e_i$ the
\emph{links} of the ring. A ring is a cubic graph without loops.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:ring-flows}
Let $R$ be the ring of $P_1,\dots,P_k$ with links $e_1,\dots,e_k$.
\begin{enumerate}
\item If $\varphi$ is a flow on $R$ and $x_i=\varphi(e_i,f_{P_i})$,
then the restriction of $\varphi$ to $P_i$ is a flow of $P_i$ from
$x_{i-1}$ to $x_i$, for every~$i$.
\item Conversely, let $x_1,\dots,x_k$ be real numbers, put $x_0=x_k$,
and let $\varphi_i$ be a flow of $P_i$ from $x_{i-1}$ to $x_i$ for
every $i$. Then the functions $\varphi_i$, together with the
contributions $x_i$ and $-x_i$ of $e_i$ at $f_{P_i}$ and at
$s_{P_{i+1}}$, form a flow on~$R$.
\end{enumerate}
\end{lemma}

\begin{proof}
The link $e_i$ is positive, so its contributions at $f_{P_i}$ and at
$s_{P_{i+1}}$ are $x_i$ and $-x_i$. Thus \textup{(F2)} holds at
$s_{P_i}$ if and only if the contributions of the edges of $P_i$ at
this vertex sum to $x_{i-1}$, and it holds at $f_{P_i}$ if and only
if the contributions of the edges of $P_i$ there sum to $-x_i$.
\end{proof}

\section{The pieces \texorpdfstring{$D_d$}{D\_d}}\label{sec:pieces}

The two-terminal graph $D_0$ is the \emph{digon}. It consists of two
vertices, its entrance and its exit, joined by a positive and a
negative edge. For $d\ge 1$ the two-terminal graph $D_d$ is defined
recursively (Figure~\hyperlink{gp:fig:pieces}{1}). It consists of
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=4pt]
\item a circuit $spfq$ of length $4$, the \emph{frame} of $D_d$, in
which the edge $sp$ is negative and the edges $sq$, $pf$ and $qf$ are
positive;
\item a copy $D'$ of $D_0$ and a copy $D''$ of $D_{d-1}$, disjoint
from each other and from the frame;
\item three positive edges, called \emph{links}: one joins $p$ to the
entrance of $D'$, one joins the exit of $D'$ to the entrance of
$D''$, and one joins the exit of $D''$ to $q$.
\end{itemize}
The entrance of $D_d$ is $s$ and its exit is $f$. The \emph{digons}
of $D_d$ are $D'$ and the digons of $D''$, the \emph{frames} of $D_d$
are its own frame and the frames of $D''$, and the \emph{links} of
$D_d$ are the three links above and the links of $D''$. The digon
$D_0$ has one digon, itself, and neither frames nor links.

\begingroup
\makeatletter\let\@gp@floatpage\relax\makeatother
\begin{figure}[htbp]
\hypertarget{gp:fig:pieces}{}%
\centering
\begin{tikzpicture}[font=\small]
  \node[gv] (a) at (0,0) {};
  \node[gv] (b) at (1.7,0) {};
  \draw[pe,marr] (a) to[bend left=45]
     node[above=1pt] {$(x+y)/2$} (b);
  \draw[ne,marr] (a) to[bend right=45]
     node[below=1pt] {$(x-y)/2$} (b);
  \draw[pe,marr=.5] (-1,0)--(a) node[midway,above=1pt] {$x$};
  \draw[pe,marr=.7] (b)--(2.7,0) node[midway,above=1pt] {$y$};
  \node at (.85,-3.2) {$D_0$};
  \begin{scope}[xshift=5.4cm]
  \node[gv,label={[label distance=-1pt]below left:$s$}] (s) at (0,0) {};
  \node[gv,label={[label distance=-1pt]below right:$f$}] (f) at (4.4,0) {};
  \node[gv,label=above:$p$] (p) at (2.2,2.2) {};
  \node[gv,label=below:$q$] (q) at (2.2,-2.2) {};
  \node[pbox] (d1) at (2.2,.85) {$D_0$};
  \node[pbox] (d2) at (2.2,-.85) {$D_{d-1}$};
  \draw[ne,marr] (s)--(p) node[midway,above left=-1pt] {$j$};
  \draw[pe,marr] (s)--(q) node[midway,below left=-1pt] {$k$};
  \draw[pe,marr] (p)--(f) node[midway,above right=-1pt] {$l$};
  \draw[pe,marr] (q)--(f) node[midway,below right=-1pt] {$h$};
  \draw[pe,marr=.62] (p)--(d1) node[midway,right=1pt] {$u$};
  \draw[pe,marr=.62] (d1)--(d2) node[midway,right=1pt] {$m$};
  \draw[pe,marr=.62] (d2)--(q) node[midway,right=1pt] {$v$};
  \draw[pe,marr=.5] (-1,0)--(s) node[midway,above=1pt] {$x$};
  \draw[pe,marr=.7] (f)--(5.4,0) node[midway,above=1pt] {$y$};
  \node at (2.2,-3.2) {$D_d$};
  \end{scope}
\end{tikzpicture}
\caption{The digon $D_0$ and the piece $D_d$ for $d\ge 1$, with a
flow from $x$ to $y$. Negative edges are dashed. Each label is the
contribution of the edge at the end from which the arrow points away,
and the two edges without a second vertex indicate links of a ring.}
\end{figure}
\endgroup
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:pieces}{}\fi

\begin{lemma}\label{lem:structure}
Let $d\ge 0$.
\begin{enumerate}
\item $D_d$ has $6d+2$ vertices, and every edge of $D_d$ lies on a
path of $D_d$ from its entrance to its exit.
\item The digons and the frames of $D_d$ are pairwise disjoint
negative circuits, and every vertex of $D_d$ lies on one of them. The
edges of $D_d$ outside these circuits are the links of $D_d$. Every
link joins vertices of two different circuits among them, every
vertex of $D_d$ other than its entrance and its exit is incident with
exactly one link, and the entrance and the exit are incident with
none.
\end{enumerate}
\end{lemma}

\begin{proof}
Both statements are clear for $d=0$. Let $d\ge 1$ and suppose that
they hold for $D''=D_{d-1}$. Then $D_d$ has $4+2+6(d-1)+2=6d+2$
vertices. The paths $spf$ and $sqf$ contain the edges of the frame.
Let $g$ be an edge of $D'$ or of $D''$, or one of the three links.
Choose paths from the entrance to the exit in $D'$ and in $D''$, the
appropriate one through $g$ if $g$ belongs to $D'$ or to $D''$.
Together with the three links and the edges $sp$ and $qf$ they form
a path from $s$ to $f$ through~$g$. This proves~(i). The frame of
$D_d$ has exactly one negative edge, and so has a digon. The three
links at $p$, between $D'$ and $D''$, and at $q$ join the frame to
$D'$, the digon $D'$ to the circuit of $D''$ through its entrance, and
the circuit of $D''$ through its exit to the frame. Now (ii) follows
from the induction hypothesis.
\end{proof}

\begin{lemma}\label{lem:digon}
Let $x$ and $y$ be real numbers. Then the digon $D_0$ has exactly one
flow from $x$ to $y$. The contributions at the entrance of its
positive and of its negative edge are
$(x+y)/2$ and $(x-y)/2$. The smaller of the two absolute values of
this flow is $\bigl\lvert\abs{x}-\abs{y}\bigr\rvert/2$ and the larger
is $(\abs{x}+\abs{y})/2$.
\end{lemma}

\begin{proof}
Let $\alpha$ and $\beta$ be the contributions at the entrance of the
positive and of the negative edge. Their contributions at the exit are
$-\alpha$ and $\beta$. The two conditions are $\alpha+\beta=x$ and
$-\alpha+\beta=-y$, which hold only for $\alpha=(x+y)/2$ and
$\beta=(x-y)/2$. Finally, $\min\set{\abs{x+y},\abs{x-y}}
=\bigl\lvert\abs{x}-\abs{y}\bigr\rvert$ and
$\max\set{\abs{x+y},\abs{x-y}}=\abs{x}+\abs{y}$.
\end{proof}

For a function $\varphi$ on the ends of the edges of $D_d$, $d\ge 1$,
that satisfies \textup{(F1)} we use the following notation. Let
$a',b'$ be the entrance and the exit of $D'$, and
$a'',b''$ those of $D''$. We put
\[
  j=\varphi(sp,s),\qquad k=\varphi(sq,s),\qquad
  l=\varphi(pf,p),\qquad h=\varphi(qf,q),
\]
\[
  u=\varphi(pa',p),\qquad m=\varphi(b'a'',b'),\qquad
  v=\varphi(b''q,b'').
\]

\begin{lemma}\label{lem:frame}
Let $d\ge 1$, let $x$ and $y$ be real numbers, and let $\varphi$ be a
function on the ends of the edges of $D_d$ that satisfies
\textup{(F1)}. Then $\varphi$ is a flow of $D_d$ from $x$ to $y$ if
and only if its restrictions to $D'$ and to $D''$ are flows from $u$
to $m$ and from $m$ to $v$, respectively, and
\begin{equation}\label{eq:frame}
  x=j+k,\qquad l=-j-u,\qquad h=k+v,\qquad y=l+h.
\end{equation}
In this case
\begin{equation}\label{eq:sums}
  x-y=2j+u-v=-2l-u-v,\qquad x+y=2k-u+v=2h-u-v.
\end{equation}
\end{lemma}

\begin{proof}
The edge $sp$ is negative, so its contribution at $p$ is $j$. The
contributions of $sq$ at $q$, of $pf$ at $f$ and of $qf$ at $f$ are
$-k$, $-l$ and $-h$. The contributions of the three links at $a'$, at
$a''$ and at $q$ are $-u$, $-m$ and $-v$. Hence the conditions at
$s$, $p$, $q$ and $f$ are $j+k=x$, $j+l+u=0$, $-k+h-v=0$ and
$-l-h=-y$, which is~\eqref{eq:frame}. The conditions at $a'$ and $b'$
say that the contributions of the edges of $D'$ sum to $u$ at $a'$
and to $-m$ at $b'$, and similarly for $D''$. The
identities~\eqref{eq:sums} follow from~\eqref{eq:frame} by
substitution.
\end{proof}

For $d\ge 1$ the signed graph $D_d$ has no automorphism that
exchanges its entrance and its exit, because the negative edge of its
frame is incident with the entrance. Nevertheless the two terminals play symmetric roles for
flows.

\begin{lemma}\label{lem:symmetry}
Let $d\ge 0$ and let $\varphi$ be a flow of $D_d$ from $x$ to $y$.
Then $D_d$ has a flow from $y$ to $x$ with the same multiset of
absolute edge values as $\varphi$. If $\varphi$ is integer-valued,
then so is this flow.
\end{lemma}

\begin{proof}
For $d=0$ this follows from \Cref{lem:digon}. Let $d\ge 1$. Define
$\psi$ by the values
\[
  (j',k',l',h')=(l,h,j,k),\qquad (u',m',v')=(u,-m,-v),
\]
by the flow of $D'$ from $u$ to $-m$, and by the negative of the
restriction of $\varphi$ to $D''$, which is a flow from $-m$ to $-v$.
The equations~\eqref{eq:frame} for $\psi$, with $y$ and $x$
exchanged, read $y=l+h$, $j=-l-u$, $k=h-v$ and $x=j+k$, and they hold
by~\eqref{eq:frame} for $\varphi$. By \Cref{lem:frame}, $\psi$ is a
flow from $y$ to $x$. By \Cref{lem:digon}, replacing $m$ by $-m$
interchanges the two contributions at the entrance of $D'$. The
other changes only permute values or reverse signs.
\end{proof}

\begin{lemma}\label{lem:integer}
Let $d\ge 0$ and let $x$ and $y$ be integers.
\begin{enumerate}
\item If $\abs{x},\abs{y}\in\set{1,2,3,4}$ and $D_d$ has an
integer-valued flow from $x$ to $y$ with all absolute values in
$\set{1,2,3,4}$, then $\set{\abs{x},\abs{y}}$ is $\set{1,3}$ or
$\set{2,4}$.
\item If $x$ and $y$ are odd, $\abs{x}\ne\abs{y}$ and
$\abs{x},\abs{y}\le 5$, then $D_d$ has an integer-valued flow from
$x$ to $y$ with all absolute values in $\set{1,\dots,5}$. If moreover
$\abs{x},\abs{y}\le 3$, the absolute values can be chosen in
$\set{1,2,3,4}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We show by induction on $d$ that $x-y$ and $x+y$ are non-zero
even integers. Then $x$ and $y$ have the same parity and
$\abs{x}\ne\abs{y}$, which leaves the two sets of the statement. For
$d=0$ the numbers $(x+y)/2$ and $(x-y)/2$ are the contributions of
\Cref{lem:digon}, which are non-zero integers. Let $d\ge 1$. By
\Cref{lem:frame} and the induction hypothesis, applied to $D'$ and to
$D''$, each of $\set{\abs{u},\abs{m}}$ and $\set{\abs{m},\abs{v}}$ is
$\set{1,3}$ or $\set{2,4}$. Hence $\abs{u}=\abs{v}$.
By~\eqref{eq:sums}, the pair $(x-y,x+y)$ equals $(2j,2k)$ if $u=v$
and $(-2l,2h)$ if $u=-v$, and $j,k,l,h$ are non-zero integers.

(ii) For $d=0$ this is \Cref{lem:digon}: the two contributions are
integers, their absolute values are at least $1$, and the larger one
is $(\abs{x}+\abs{y})/2\le 4$. Let $d\ge 1$ and put $j=(x-y)/2$ and
$k=(x+y)/2$. These are non-zero integers with $\abs{j}\ne\abs{k}$ and
$\abs{j},\abs{k}\le 4$. At most one of them has absolute value $1$,
so there is $\varepsilon\in\set{1,-1}$ with $\varepsilon\ne -j$ and
$\varepsilon\ne -k$; if $\abs{j}=1$ or $\abs{k}=1$ we take
$\varepsilon=j$ or $\varepsilon=k$, respectively. Put
$u=v=\varepsilon$, $m=3$, $l=-j-\varepsilon$ and $h=k+\varepsilon$.
Then $l$ and $h$ are non-zero, their absolute values are at most
$5$, and~\eqref{eq:frame} holds because $j+k=x$ and $l+h=k-j=y$. By
\Cref{lem:digon} and the induction hypothesis, $D'$ has a flow from
$\varepsilon$ to $3$ and $D''$ has a flow from $3$ to $\varepsilon$
with the required properties, and \Cref{lem:frame} yields the flow
of~$D_d$. If $\abs{x},\abs{y}\le 3$, then
$\set{\abs{j},\abs{k}}=\set{1,2}$. For $\varepsilon=j$ we get
$\abs{l}=2$ and $\abs{h}=\abs{k+j}\in\set{1,3}$, and for
$\varepsilon=k$ we get $\abs{h}=2$ and $\abs{l}=\abs{j+k}\in\set{1,3}$.
The flows of $D'$ and $D''$ again have all absolute values at
most~$4$.
\end{proof}

By the \emph{ring of pieces} $D_{d_1},\dots,D_{d_k}$ we mean the ring
of pairwise disjoint copies of these two-terminal graphs. Its
\emph{digons} and \emph{frames} are those of the $k$ pieces. For
$t\ge 1$ the ring of $2t+1$ digons is the basic graph
$N^\sigma_{2t+1}$.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:rings}
Let $k\ge 2$, let $d_1,\dots,d_k\ge 0$, and let $R$ be the ring of
the pieces $D_{d_1},\dots,D_{d_k}$.
\begin{enumerate}
\item $R$ is a connected bridgeless cubic graph with
$\sum_{i=1}^{k}(6d_i+2)$ vertices.
\item If $k$ is even, then $R$ has a nowhere-zero $5$-flow.
\item If $k$ is odd, then $R$ is flow-admissible and $\Phi(R)=6$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The number of vertices is given by \Cref{lem:structure}. By the
same lemma, every edge of the $i$-th piece lies on a path of this
piece from its entrance to its exit. Such a path, paths from the
entrance to the exit in the other pieces, and the $k$ links form a
circuit. Thus every edge of $R$ lies on a circuit that passes
through all the pieces, so $R$ is connected and bridgeless.

(ii), (iii) Let $\tau$ be the permutation $(1\,3)(2\,4)$ of
$\set{1,2,3,4}$. Suppose that $R$ has a nowhere-zero $5$-flow, and
let $x_1,\dots,x_k$ be the contributions of
\Cref{lem:ring-flows}(i). By \Cref{lem:integer}(i),
$\abs{x_i}=\tau(\abs{x_{i-1}})$ for every $i$. Hence $\tau^k$ fixes
$\abs{x_k}$, and $k$ is even. Conversely, let $k$ be even, put
$x_i=1$ for even $i$ and $x_i=3$ for odd $i$, and take flows of the
pieces from $x_{i-1}$ to $x_i$ as in \Cref{lem:integer}(ii).
\Cref{lem:ring-flows}(ii) gives a nowhere-zero $5$-flow. If $k$ is
odd, then $k\ge 3$; put $x_k=5$, $x_i=1$ for even $i<k$ and $x_i=3$
for odd $i<k$. Then $x_{i-1}\ne x_i$ for all $i$, and the same two
lemmas give a nowhere-zero $6$-flow. Since $R$ has no nowhere-zero
$5$-flow, $\Phi(R)=6$.
\end{proof}

\section{The circular flow number}\label{sec:gap}

\begin{lemma}\label{lem:separation}
Let $\delta\ge 0$ be a real number and let $d\ge 0$ be an integer
with $d\delta<2$. Let $x$ and $y$ be real numbers with
$\abs{x},\abs{y}\in[1,3+\delta]$. If $D_d$ has a flow from $x$ to $y$
with all absolute values in $[1,3+\delta]$, then
\[
  \bigl\lvert\abs{x}-\abs{y}\bigr\rvert\ge 2-d\delta.
\]
\end{lemma}

\begin{proof}
For $d=0$ this holds by \Cref{lem:digon}. Let $d\ge 1$ and put
$c=2-(d-1)\delta$, so that $0<c\le 2$. By \Cref{lem:frame} and the
induction hypothesis,
\[
  \bigl\lvert\abs{u}-\abs{m}\bigr\rvert\ge 2\qquad\text{and}\qquad
  \bigl\lvert\abs{m}-\abs{v}\bigr\rvert\ge c.
\]
If one of $\abs{u},\abs{v}$ were larger than $\abs{m}$ and the other
smaller, then they would differ by at least
$2+c=4-(d-1)\delta>2+\delta$, which is impossible for two numbers of
the interval $[1,3+\delta]$. If both are larger than $\abs{m}$, they
lie in $[\abs{m}+c,3+\delta]$, and if both are smaller, they lie in
$[1,\abs{m}-c]$. Since $1\le\abs{m}\le 3+\delta$, in either case
\[
  \bigl\lvert\abs{u}-\abs{v}\bigr\rvert\le 2+\delta-c=d\delta.
\]
If $u$ and $v$ have the same sign, then $\abs{u-v}\le d\delta$, and
the first expressions in~\eqref{eq:sums} give
$\abs{x-y}\ge 2\abs{j}-d\delta$ and $\abs{x+y}\ge 2\abs{k}-d\delta$.
If they have opposite signs, then $\abs{u+v}\le d\delta$, and the
second expressions give $\abs{x-y}\ge 2\abs{l}-d\delta$ and
$\abs{x+y}\ge 2\abs{h}-d\delta$. All of $\abs{j},\abs{k},\abs{l},\abs{h}$
are at least $1$, and
$\bigl\lvert\abs{x}-\abs{y}\bigr\rvert=\min\set{\abs{x-y},\abs{x+y}}$.
\end{proof}

\begin{lemma}\label{lem:rows}
Let $n\ge 1$ and $d\ge 0$ be integers with $2d\le n$. Then $D_d$ has
integer-valued flows
\[
  \text{from } n \text{ to } 3n-2d\qquad\text{and}\qquad
  \text{from } 3n+2 \text{ to } n+2+2d
\]
with all absolute values in $[n,3n+2]$.
\end{lemma}

\begin{proof}
For $d=0$ the flows of the digon from $n$ to $3n$ and from $3n+2$ to
$n+2$ have the contributions $2n,-n$ and $2n+2,n$, by
\Cref{lem:digon}. For $d\ge 1$ we use induction on $d$ and the
following values.
\[
\renewcommand{\arraystretch}{1.15}
\setlength{\arraycolsep}{4pt}
\begin{array}{c@{\quad}cccc@{\quad}ccc}
\toprule
 & j & k & l & h & u & m & v\\
\midrule
n\to 3n-2d & 2n+2 & -n-2 & n & 2n-2d & -3n-2 & n & 3n-2d+2\\
3n+2\to n+2+2d & 2n & n+2 & -n & 2n+2+2d & -n & 3n+2 & n+2d\\
\bottomrule
\end{array}
\]
In both rows the equations~\eqref{eq:frame} hold, and the absolute
values of the seven entries lie in $[n,3n+2]$ because $2\le 2d\le n$.
The flow of $D'$ from $u$ to $m$ has the contributions $-n-1,-2n-1$
in the first row and $n+1,-2n-1$ in the second. The flow of $D''$
from $m$ to $v$ is the flow of $D_{d-1}$ from $n$ to $3n-2(d-1)$ in
the first row and from $3n+2$ to $n+2+2(d-1)$ in the second. The
assertion follows from \Cref{lem:frame}.
\end{proof}

For an integer $n\ge 1$ put
\[
  a=\Bigl\lfloor\frac{n-1}{2}\Bigr\rfloor,\qquad
  b=\Bigl\lfloor\frac{n}{2}\Bigr\rfloor,
\]
so that $a\le b$ and $a+b=n-1$, and let $G_n$ be the ring of the
pieces $D_a$, $D_b$ and $D_0$. The graph $G_1$ is the basic graph
$N^\sigma_3$. The graph $G_2$ is the ring of $D_0$, $D_1$ and $D_0$;
it consists of a negative circuit $spfq$ of length $4$ in which each
of the pairs $\set{p,q}$ and $\set{s,f}$ is joined by a chain of two
digons. The graph $G_3$ is the ring of $D_1$, $D_1$ and $D_0$
(Figure~\hyperlink{gp:fig:small}{2}).

\begingroup
\makeatletter\let\@gp@floatpage\relax\makeatother
\begin{figure}[htbp]
\hypertarget{gp:fig:small}{}%
\centering
\begin{tikzpicture}[scale=.8]
  \gpframe{A}{0}
  \gpdigon{E}{3.1}{0}{0}
  \gpdigon{F}{4.5}{0}{0}
  \draw[pe] (Af)--(Ea) (Eb)--(Fa);
  \draw[pe,rounded corners=7pt] (Fb)--(5.7,0)--(5.7,-2.5)--(-.6,-2.5)
     --(-.6,0)--(As);
  \node at (2.55,-3.15) {$G_2$};
  \begin{scope}[shift={(7.3,0)}]
  \gpframe{B}{0}
  \gpframe{C}{3.3}
  \gpdigon{K}{6.4}{0}{0}
  \draw[pe] (Bf)--(Cs) (Cf)--(Ka);
  \draw[pe,rounded corners=7pt] (Kb)--(7.6,0)--(7.6,-2.5)--(-.6,-2.5)
     --(-.6,0)--(Bs);
  \node at (3.5,-3.15) {$G_3$};
  \end{scope}
\end{tikzpicture}
\caption{The graphs $G_2$ and $G_3$. Negative edges are dashed.}
\end{figure}
\endgroup
\ifnum\value{figure}=2\relax\else
  \PackageError{graph-puzzles}{Check references to fig:small}{}\fi

\begin{theorem}\label{thm:family-all}
For every integer $n\ge 1$ the signed graph $G_n$ is a connected
bridgeless cubic graph of order $6n$ with $\Phi(G_n)=6$ and
$\Phic(G_n)=4+2/n$.
\end{theorem}

\begin{proof}
By \Cref{prop:rings}, $G_n$ is connected, bridgeless and cubic, it
has $(6a+2)+(6b+2)+2=6n$ vertices, and $\Phi(G_n)=6$.

Suppose that $G_n$ has a circular $r$-flow $\varphi$ with $r<4+2/n$.
Let $x_1,x_2,x_3$ be the contributions of \Cref{lem:ring-flows}(i)
and put $x_0=x_3$. The restrictions of $\varphi$ to the three pieces
are flows of $D_a$ from $x_0$ to $x_1$, of $D_b$ from $x_1$ to $x_2$
and of $D_0$ from $x_2$ to $x_3$, with all absolute values in
$[1,r-1]$. By \Cref{lem:digon},
$\bigl\lvert\abs{x_2}-\abs{x_3}\bigr\rvert\ge 2$, so $r\ge 4$. Put
$\delta=r-4$. Then $0\le\delta<2/n$ and $a\delta\le b\delta<1$, and
\Cref{lem:separation} gives
\[
  \bigl\lvert\abs{x_0}-\abs{x_1}\bigr\rvert\ge 2-a\delta,\qquad
  \bigl\lvert\abs{x_1}-\abs{x_2}\bigr\rvert\ge 2-b\delta,\qquad
  \bigl\lvert\abs{x_2}-\abs{x_0}\bigr\rvert\ge 2.
\]
Let $t_1\le t_2\le t_3$ be the numbers
$\abs{x_0},\abs{x_1},\abs{x_2}$ in increasing order. The differences
$t_2-t_1$ and $t_3-t_2$ belong to two different pairs of these three
numbers, so
\[
  t_3-t_1\ge(2-a\delta)+(2-b\delta)=4-(n-1)\delta.
\]
On the other hand $t_3-t_1\le r-2=2+\delta$. Hence $n\delta\ge 2$, a
contradiction. Thus $\Phic(G_n)\ge 4+2/n$.

For the converse inequality we construct a flow on $G_n$ with all
absolute values in $[n,3n+2]$; dividing it by $n$ gives a circular
$(4+2/n)$-flow. By \Cref{lem:rows} with $d=a$, the piece $D_a$ has
such a flow from $n$ to $3n-2a$. By \Cref{lem:rows} with $d=b$ and by
\Cref{lem:symmetry}, the piece $D_b$ has such a flow from $n+2+2b$
to $3n+2$, and $n+2+2b=3n-2a$ because $a+b=n-1$. By
\Cref{lem:digon}, the flow of $D_0$ from $3n+2$ to $n$ has the
contributions $2n+1$ and $n+1$. By \Cref{lem:ring-flows}(ii) these
three flows and the contributions $3n-2a$, $3n+2$ and $n$ of the
links form a flow on $G_n$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:family,cor:conjectures}]
\Cref{thm:family} is the case $n\ge 2$ of \Cref{thm:family-all}, and
part~(i) of the corollary follows at once. For~(ii), let $n\ge 2$.
Then $G_n$ is flow-admissible with $\Phi(G_n)=6$ and
$\Phic(G_n)<6$. Moreover $b\ge 1$, so $G_n$ contains a frame.
By \Cref{thm:rings-irreducible} below, $G_n$ is not switching
equivalent to a member of $\cM$. In particular it does not belong
to $\cM$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:supremum}]
Let $(G,\sigma)$ be a flow-admissible signed cubic graph. If
$\Phic(G,\sigma)<4$, then $\Phi(G,\sigma)-\Phic(G,\sigma)=0$ by
\Cref{lem:below-four}. Otherwise
$\Phi(G,\sigma)-\Phic(G,\sigma)\le 6-4=2$ by
\citep[Theorem~1.1]{HLLL26}. The connected bridgeless graphs $G_n$
satisfy $\Phi(G_n)-\Phic(G_n)=2-2/n$, which tends to~$2$.
\end{proof}

\section{Extensions}\label{sec:extensions}

In this section we show that the rings of pieces are irreducible.
The definitions of the two extensions are those of the Introduction;
for graphs with parallel edges, the neighbours $u_1,u_2,u_3$ of a
vertex $u$ of degree $3$ are the vertices at the other ends of the
three edges at $u$, none of which is a loop.

\begin{lemma}\label{lem:balanced-sets}
Let $R$ be a ring of $k\ge 2$ pieces, and let $X$ be a proper subset
of $V(R)$ with at least two elements such that $R[X]$ is balanced.
Then $\abs{\delta(X)}\ge 4$.
\end{lemma}

\begin{proof}
By \Cref{lem:structure}(ii), the digons and the frames of $R$ are
pairwise disjoint negative circuits that cover $V(R)$, and the other
edges of $R$ form a perfect matching, each of whose edges joins two
different circuits among them. This holds for the links of the ring
as well, because $k\ge 2$. Since $R[X]$ is balanced, $X$ contains
the vertex set of none of these circuits. If $C$ is one of them and
$X$ meets $C$, then at least two edges of $C$ belong to $\delta(X)$.
Hence $\abs{\delta(X)}\ge 4$ if $X$ meets two of the circuits.
Otherwise $X$ is contained in the vertex set of one circuit $C$, and
the matching edges at the vertices of $X$ have their other ends
outside $C$. These are at least two further edges of $\delta(X)$.
\end{proof}

\begin{lemma}\label{lem:extension}
Let $(G',\sigma')$ be a signed cubic graph such that
$\abs{\delta(X)}\ge 4$ for every proper subset $X$ of $V(G')$ with at
least two elements for which $G'[X]$ is balanced.
\begin{enumerate}
\item $(G',\sigma')$ is not an edge-extension of a signed graph.
\item If $(G',\sigma')$ is a vertex-extension of a signed graph
$(G,\sigma)$ by a graph $H$, then $H$ consists of two vertices and
three parallel edges, and $(G',\sigma')$ is isomorphic to
$(G,\sigma)$.
\end{enumerate}
In particular, $(G',\sigma')$ is irreducible.
\end{lemma}

\begin{proof}
Neither kind of extension changes the degree of a vertex that is not
deleted. Thus, if $(G',\sigma')$ is an extension of $(G,\sigma)$ by
$H$, every vertex of $H$ has degree $3$, with the possible exception
of the deleted vertex in the case of a vertex-extension, which has
degree $3$ by definition. So $H$ is a bridgeless cubic graph, and it
has no loops, because the third edge at a vertex with a loop is a
bridge.

(i) Suppose that $(G',\sigma')$ is an edge-extension, obtained by
deleting edges $u_1u_2$ of $G$ and $v_1v_2$ of $H$ and adding
$u_1v_1$ and $u_2v_2$. Put $X=V(H)$. Then $G'[X]$ is $H$ with one
edge deleted, all of whose edges are positive, and
$\delta(X)=\set{u_1v_1,u_2v_2}$. Moreover $\abs{X}\ge 2$ and
$u_1\notin X$, which contradicts the hypothesis.

(ii) Let $u$ and $v$ be the deleted vertices and put
$X=V(H)\setminus\set{v}$. Then $G'[X]=H-v$ has only positive edges,
$\delta(X)$ consists of the three new edges, and $u_1\notin X$. By
the hypothesis $\abs{X}\le 1$. Since $H$ has no loops, $X$ consists
of one vertex $w$, and $H$ consists of $v$, $w$ and three parallel
edges. The new edges join $w$ to $u_1,u_2,u_3$ with the signs of
$uu_1,uu_2,uu_3$, so replacing $w$ by $u$ is an isomorphism from
$(G',\sigma')$ to $(G,\sigma)$.

The hypothesis is invariant under switching, because switching does
not change which induced subgraphs are balanced. Hence (i) and (ii)
apply to every signed graph switching equivalent to $(G',\sigma')$,
and $(G',\sigma')$ is irreducible.
\end{proof}

For a set $\cB$ of signed graphs let $\cM(\cB)$ consist of the signed
graphs switching equivalent to members of $\cB$ and of all signed
graphs that arise from them by a finite sequence of vertex- and
edge-extensions. Thus $\cM=\cM(\cB)$ when $\cB$ is the set of basic
graphs.

\begin{lemma}\label{lem:generated}
Let $(G',\sigma')$ be as in \Cref{lem:extension}, and suppose that it
is switching equivalent to a member of $\cM(\cB)$. Then there are a member
$(B,\beta)$ of $\cB$ and an isomorphism from $G'$ to $B$ that carries
$\sigma'$ to a signature switching equivalent to $\beta$.
\end{lemma}

\begin{proof}
There are signed graphs $M_0,M_1,\dots,M_t$ such that $M_0$ is
switching equivalent to a member of $\cB$, each $M_i$ with $i\ge 1$
is a vertex- or edge-extension of $M_{i-1}$, and $M_t$ is switching
equivalent to $(G',\sigma')$. The hypothesis of \Cref{lem:extension}
is invariant under switching and under isomorphism, so it holds for
$M_t$. By that lemma $M_t$ is isomorphic to $M_{t-1}$ if $t\ge 1$,
and then the hypothesis holds for $M_{t-1}$. Repeating this argument
we see that $M_t$ is isomorphic to $M_0$, which is switching
equivalent to a member of $\cB$.
\end{proof}

\begin{theorem}\label{thm:rings-irreducible}
Let $R$ be the ring of the pieces $D_{d_1},\dots,D_{d_k}$, where
$k\ge 2$. Then $R$ is irreducible. If $d_i\ge 1$ for some $i$, then
$R$ is not switching equivalent to a member of $\cM$.
\end{theorem}

\begin{proof}
By \Cref{lem:balanced-sets} the ring $R$ satisfies the hypothesis of
\Cref{lem:extension}, so it is irreducible. Suppose that $d_i\ge 1$
and that $R$ is switching equivalent to a member of $\cM$. By
\Cref{lem:generated} the underlying graph of $R$ is isomorphic to
that of a basic graph. The Petersen graph and the cube have no
parallel edges, whereas $R$ contains a digon. In $N^\sigma_{2t+1}$
every vertex is incident with two parallel edges. In $R$ the three
edges at a vertex of the frame of $D_{d_i}$ lead to three different
vertices: two of these edges belong to the frame, which is a circuit
of length $4$, and the third is a link, which leads to another
circuit. This is a contradiction.
\end{proof}

In particular, the graphs $G_n$ with $n\ge 2$ are irreducible, and
\Cref{thm:rings-irreducible} excludes them from $\cM$ without the use
of the circular flow number.

\begin{proof}[Proof of \Cref{thm:irreducible}]
Let $m\ge 1$ and $k=4m+1$. For a sequence
$w=(w_1,\dots,w_k)\in\set{0,1}^k$ with exactly $2m$ entries equal to
$1$ let $R_w$ be the ring of the pieces $D_{w_1},\dots,D_{w_k}$. By
\Cref{prop:rings,thm:rings-irreducible}, $R_w$ is a connected
bridgeless irreducible signed cubic graph with flow number $6$, and
its order is $8\cdot 2m+2(2m+1)=20m+2$.

We show that the underlying graph of $R_w$ determines $w$ up to
rotations and reflections of the sequence. The digons of $R_w$ are
its pairs of parallel edges. After the deletion of the vertices of
all digons there remain the frames and the links that join the exit
of a copy of $D_1$ to the entrance of the next piece, if this piece
is also a copy of $D_1$. Since some piece is a digon, each of these
links is a bridge of the remaining graph, and the circuits of the
remaining graph are the frames. Let $\Gamma$ be the graph whose
vertices are the digons and the frames of $R_w$, two of them being
adjacent if an edge of $R_w$ joins them. The $k$ pieces give a
circuit $C$ of length $k$ in $\Gamma$ that passes through the frames
of the copies of $D_1$ and through the pieces that are digons, in
the order of the ring. Each frame is, in addition, adjacent to the
two digons inside its copy of $D_1$, which are adjacent to each other
and have no further neighbours. Since $k\ge 5$, two adjacent vertices
of $C$ have no common neighbour on $C$. Hence the digons that do not
lie on $C$ are the digons that have a common neighbour with an
adjacent digon. Deleting them from $\Gamma$ leaves the circuit $C$,
on which the frames mark the entries of $w$ equal to $1$.

Thus an isomorphism between the underlying graphs of $R_w$ and
$R_{w'}$ maps $w$ to a rotation or a reflection of $w'$. There are
$\binom{4m+1}{2m}$ sequences $w$, and at most $2(4m+1)$ of them give
isomorphic graphs.
\end{proof}

\begin{corollary}\label{cor:basis}
Let $\cB$ be a set of signed graphs such that every flow-admissible
signed graph without a nowhere-zero $5$-flow is switching equivalent
to a member of $\cM(\cB)$. Then for every $m\ge 1$ the set $\cB$
contains at least $\binom{4m+1}{2m}/(8m+2)$ signed graphs of order
$20m+2$ with pairwise non-isomorphic underlying graphs. In
particular $\cB$ is infinite.
\end{corollary}

\begin{proof}
Each graph $R_w$ of the preceding proof is flow-admissible and has no
nowhere-zero $5$-flow. By \Cref{lem:balanced-sets,lem:generated} the
underlying graph of $R_w$ is isomorphic to that of a member of $\cB$,
and non-isomorphic graphs $R_w$ require different members.
Each $R_w$ contains both a digon and a frame, so its underlying
graph differs from every basic graph by the argument of
\Cref{thm:rings-irreducible}. Thus infinitely many new basic graphs
would be necessary.
\end{proof}

\section{Simple graphs of large girth}\label{sec:girth}

Let $(G,\sigma)$ be a connected bridgeless signed cubic graph. Such
a graph has no loops. Let $H$ be a connected simple bipartite cubic
graph, let $o$ be a vertex of $H$ and let $o_1,o_2,o_3$ be its
neighbours. For every vertex $v$ of $G$ number the three ends
incident with $v$ by $1,2,3$ and take a copy $H_v$ of $H-o$, these
copies being pairwise disjoint; let $v^i$ denote the copy of $o_i$ in
$H_v$. The signed graph $G^H$ is the union of the graphs $H_v$, all
of whose edges are positive, together with one edge $e^H$ for every
edge $e$ of $G$: if the ends of $e$ are the end number $i$ at $v$ and
the end number $j$ at $w$, then $e^H$ joins $v^i$ to $w^j$ and has
the sign $\sigma(e)$. In the terminology of the Introduction, $G^H$
arises from $(G,\sigma)$ by a sequence of vertex-extensions.

\begin{proposition}\label{prop:replacement}
Let $(G,\sigma)$ and $H$ be as above, and let $\gamma\ge 4$ be the
girth of $H$.
\begin{enumerate}
\item $G^H$ is a simple connected bridgeless cubic graph of girth at
least $\gamma$.
\item For every set $S$ of real numbers, $G^H$ has a flow with all
absolute values in $S$ if and only if $(G,\sigma)$ has one, and the
same holds for integer-valued flows. Consequently $G^H$ is
flow-admissible if and only if $(G,\sigma)$ is, and then the two
signed graphs have the same flow number and the same circular flow
number.
\end{enumerate}
\end{proposition}

\begin{proof}
We first note two properties of $H$. It has no bridge: if $xy$ were
a bridge, then in the component of $H-xy$ that contains $x$, with
colour classes $A\ni x$ and $B$, counting the ends of edges would
give $3\abs{A}-1=3\abs{B}$. And $H-o$ is connected: otherwise one of
its components would be joined to $o$ by exactly one edge, which
would be a bridge. By the second argument, $G-v$ is connected
for every vertex $v$ of~$G$.

(i) Every vertex $v^i$ has lost one edge of $H$ and received one edge
$e^H$, so $G^H$ is cubic. It is connected because $G$ and the graphs
$H_v$ are. Let $C$ be a circuit of $G^H$. If $C$ lies in some $H_v$,
its length is at least $\gamma$. Otherwise $C$ contains an edge
$e^H$, and it meets at least two of the graphs $H_v$, since $G$ has
no loops. If $C$ meets $H_v$, then a component of $C\cap H_v$ is a
path joining two of the vertices $v^1,v^2,v^3$, say $v^i$ and $v^j$,
with $i\ne j$, because each of these vertices is incident with only
one edge outside $H_v$. This path and the edges $oo_i$ and $oo_j$
correspond to a circuit of $H$, so the path has at least $\gamma-2$
edges. Hence $C$ has at least $2(\gamma-2)+2\ge\gamma$ edges. In
particular $G^H$ has neither loops nor parallel edges.

To see that $G^H$ is bridgeless, first let $e$ be an edge of $G$ and
let $C$ be a circuit of $G$ through $e$. Replacing each vertex $v$
of $C$ by a path of $H_v$ between the two vertices at which the
edges of $C$ are attached gives a circuit of $G^H$ through $e^H$.
Now let $g$ be an edge of some $H_v$. It lies on a circuit of $H$.
If this circuit avoids $o$, it is a circuit of $H_v$. Otherwise it
yields a path of $H_v$ through $g$ from $v^i$ to $v^j$ with $i\ne j$.
Let $e$ and $e'$ be the edges of $G$ with the ends number $i$ and
$j$ at $v$, and let $w$ and $w'$ be the vertices at their other
ends. A path of
$G-v$ from $w$ to $w'$, treated as before, closes the path through
$g$, $e^H$ and $e'^H$ to a circuit of $G^H$. If $w=w'$, use a path
in $H_w$ between the distinct vertices where $e^H$ and $e'^H$
attach.

(ii) Let $\varphi$ be a flow on $G^H$. Give each end of an edge $e$
of $G$ the value of $\varphi$ on the corresponding end of $e^H$. Then
\textup{(F1)} holds. Summing \textup{(F2)} over the vertices of $H_v$,
in which the two contributions of every edge of $H_v$ cancel, we see
that the contributions of the three edges $e^H$ at $v^1,v^2,v^3$ sum
to zero. Thus we obtain a flow on $(G,\sigma)$ whose absolute values
are among those of $\varphi$.

Conversely, let $\psi$ be a flow on $(G,\sigma)$. By K\H{o}nig's
theorem the edges of $H$ can be properly coloured with the colours
$1,2,3$, and we may assume that $oo_i$ has colour $i$. Let $A$ be
the bipartition class of $H$ that contains $o$, and $B$ the other one, so
that $o_1,o_2,o_3\in B$. For a vertex $v$ of $G$ let $a_i$ be the
value of $\psi$ on the end number $i$ at $v$; then $a_1+a_2+a_3=0$.
On every edge of $H_v$ of colour $i$ put the contribution $a_i$ at
its end in $B$ and $-a_i$ at its end in $A$, and give the ends of
every edge $e^H$ the values of $\psi$ on the ends of $e$. Then
\textup{(F1)} holds. A vertex of $H_v$ in $A$, and a vertex in $B$
other than $v^1,v^2,v^3$, is incident with edges of all three colours
in $H_v$, so the contributions at it sum to $\mp(a_1+a_2+a_3)=0$. At
$v^i$ the edges of $H_v$ have the two colours different from $i$ and
contribute $-a_i$ together, and the edge outside $H_v$ contributes
$a_i$. The resulting flow on $G^H$ has the same set of absolute
values as $\psi$ and retains integrality whenever $\psi$ is integral.
\end{proof}

\begin{proof}[Proof of \Cref{thm:girth}]
Let $n\ge 2$ and $g\ge 3$. By the construction of
Weiss~\citep{W84}, described in \citep[Section~2]{K96}, there is a
connected bipartite cubic graph $H$ of girth at least
$\max\set{g,4}$. It has no loops because it is bipartite, and no
parallel edges because its girth is at least $4$. By \Cref{prop:replacement} and
\Cref{thm:family-all}, the signed graph $G_n^H$ has the required
properties.
\end{proof}

\section{Open questions}\label{sec:questions}

Every counterexample constructed here has an edge cut of size
$2$: in a ring of pieces the two edges that join a digon to the rest
of the graph form such a cut, and the construction of
\Cref{sec:girth} preserves it.

\begin{question}\label{q:three-connected}
Do \Cref{conj:gap,conj:family} hold for $3$-edge-connected signed
cubic graphs?
\end{question}

By \Cref{thm:supremum} the difference $\Phi-\Phic$ of a
flow-admissible signed cubic graph is at most $2$, and by
\Cref{thm:family} it takes the value $2-2/n$ for every integer
$n\ge 2$. If it equals $2$, then $\Phic\ge 4$ by
\Cref{lem:below-four} and $\Phi\le 6$ by the $6$-flow theorem, so
that $\Phi=6$ and $\Phic=4$.

\begin{question}\label{q:gap-two}
Is there a flow-admissible signed cubic graph with $\Phi-\Phic=2$?
\end{question}

\paragraph{Formalisation.}
The \href{https://github.com/gexahedron/graph-puzzles-lean/tree/d3c2b8b9ebcf7068d8a58c7542d7a1efde4ef233/GraphPuzzles/SignedFlowSix}{Lean proofs} of the main results are included
with the source of this paper. For the upper bound in
\Cref{thm:supremum} the formalisation takes the $6$-flow theorem
of Han, Li, Lu and Luo as a hypothesis. The counterexamples and
the lower bound are independent of this hypothesis.

\Needspace{23\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}

\endgroup
\end{document}